\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,graphicx,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{deepsea}{RGB}{19,79,115}
\definecolor{lagoon}{RGB}{14,117,108}
\definecolor{ochre}{RGB}{161,76,28}
\definecolor{mist}{RGB}{238,245,248}
\usepackage[colorlinks=true,linkcolor=deepsea,citecolor=lagoon,urlcolor=deepsea,pdfauthor={Eren Ercan}]{hyperref}
\newcommand{\reslink}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\maprow}[3]{\reslink{#1}& #2 & #3\\[2pt]}
\newenvironment{resultmap}{\par\medskip\noindent\begin{minipage}{\linewidth}
\centering\small\textsc{Table of results}\par\smallskip
\begin{tabular}{@{}p{.073\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule\textbf{Link}&\textbf{Hypotheses}&\textbf{Conclusion}\\\midrule}
{\bottomrule\end{tabular}\end{minipage}\par\medskip}
\colorlet{ink}{lagoon}\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}\newcommand{\PP}{\mathbb P}\newcommand{\N}{\mathbb N}
\newcommand{\G}{\mathbb Z[i]}\newcommand{\NR}{\operatorname{N}}

\title[Joint mapping degrees on Beauville's threefold]{Arithmetic recognition, NP-completeness and undecidability for joint mapping degrees on Beauville's threefold}
\author[Eren Ercan]{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Arithmetic recognition, NP-completeness and undecidability for joint mapping degrees on Beauville's threefold}}
\begin{document}
\begin{abstract}
On Beauville's rigid Calabi--Yau threefold, prescribing a suitable fixed list of the degrees of triple projections of a map to a product of projective lines is a computably enumerable complete problem. One prescribed entry varies as $9n^2$ and every other prescribed entry is zero or nine. The same inputs admit continuous maps, complex morphisms and morphisms over $\Q$. We determine the entire degree arrays by norms of Eisenstein determinants. For both three-column sources full-array membership belongs to $\mathrm{NP}\cap\mathrm{coNP}$.
In binary complexity it is equivalent under polynomial truth-table
reductions to two fixed arithmetic predicates, representation by an
Eisenstein norm and by a cube times such a norm. Both are already
encoded by four labels. The analogous theorem holds over the Gaussian
integers and for rational morphisms. When all one-row replacements of a nonzero triple are prescribed, the variable-list problem is $\mathrm{NP}$-complete on all three sources, even with entries zero and the least positive degree alone. This includes morphisms over $\Q$. The problem on Beauville's threefold is $\mathrm{NP}$-complete, even with entries nine and twenty-seven alone. With zero also allowed this hardness persists when every omitted triple contains one distinguished label. On the set of pencils with connected geometric generic fibre, the ternary predicates of joint degree zero and nine interpret first-order arithmetic. Their parameter-free positive existential theory is computably enumerable complete. A Gaussian scalar quotient gives the undecidable sublist problem with constant sixteen and the same interpretation of arithmetic. The construction extends to a fixed simply connected spin projective threefold with ample canonical bundle. No homology or cohomology classes in the source are marked.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\begin{resultmap}
\maprow{thm:unmarked}{A fixed sublist on Beauville's threefold}{For each computably enumerable set a suitable list encodes membership through $9n^2$.}
\maprow{thm:arrays}{Quartic scalar quotient}{Gaussian determinant norms give the arrays with factor $16$.}
\maprow{thm:beauville}{Cubic scalar quotient}{The factor is $9$ over the Eisenstein integers. Affirmative sublist inputs have rational witnesses.}
\maprow{thm:arithmetic}{Connected-fibre pencils}{Two ternary predicates interpret arithmetic.}
\maprow{thm:spin}{Spin source with ample canonical bundle}{Four columns give a sum of squared minors.}
\maprow{prop:complete}{Every entry prescribed}{Membership is uniformly decidable in all three geometries.}
\maprow{star}{A base triple and its replacements}{Short certificates and NP-completeness with entries $9,27$ on Beauville's threefold.}
\maprow{sign}{Three geometries, two allowed values}{The reduction uses only sign coordinates and works over $\Q$.}
\maprow{full}{Three-column sources, all entries}{Finite projective reconstruction and two fixed tests give $\mathrm{NP}\cap\mathrm{coNP}$.}
\maprow{profiles}{All three sources}{Polynomial complexity in the width and largest magnitude.}
\maprow{almost}{All omissions through one label}{The partial problem can still be NP-complete.}
\end{resultmap}
\section{The joint degrees}
Let $Y$ be a smooth projective complex threefold, oriented by its complex structure, and let $f=(f_1,\ldots,f_r):Y\to(\PP^1)^r$. For a triple $a<b<c$ put
\[
 d_{abc}(f)=\deg(f_a,f_b,f_c)
 =\int_Y f_a^*u\,f_b^*u\,f_c^*u,\qquad
 u=c_1(\OO_{\PP^1}(1)).
\]
Permuting the three factors preserves this degree. A finite choice of triples selects ordinary topological degrees of maps between six-dimensional manifolds. All coordinates of $f$ are free to vary. In earlier examples a self-degree on a five-manifold records a ratio through a cyclic cover \cite{self}, and the number of cells needed to kill a class on a six-manifold measures an integral rank \cite{cells}. Here each individual degree set is an arithmetic progression. The common rows of the different projections impose the incidence conditions that permit arithmetic.

\begin{theorem}\label{thm:unmarked}
Let $Z$ be Beauville's rigid Calabi--Yau threefold, the resolution of $E_3^3/\mu_3$ for $E_3:y^2=x^3+1$. For each computably enumerable $S\subseteq\Z_{\ge0}$ there are a fixed $r$ and a fixed list of triples such that a degree prescription on this list with entries zero, nine and one varying entry $9n^2$ is attained precisely for $n\in S$. This holds for continuous maps and for morphisms over $\Q$. The unlisted entries are unrestricted. One fixed list gives a many-one complete problem. Membership in the fully specified array is decidable uniformly in $r$.
\end{theorem}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.68cm,y=.35cm,>=stealth,every node/.style={font=\footnotesize}]
\begin{scope}
\draw[->,gray] (-.2,0)--(5.9,0);\draw[->,gray] (0,-.2)--(0,4.2);
\draw[dashed,gray] (2,0)--(2,3)--(0,3);
\draw[ink,thick] (1.58,3.42)--(5.2,-.2);
\fill[ink] (2,3) circle (2pt) node[above right] {$(2,3)$};\fill[ink] (5,0) circle (2pt) node[above right] {$(5,0)$};
\node at (2.8,-1.35) {Addition using direction $J$};
\end{scope}
\begin{scope}[xshift=6.05cm]
\draw[->,gray] (-.2,0)--(3.6,0);\draw[->,gray] (0,-.2)--(0,6.8);
\draw[ink,thick] (0,0)--(2.13,6.39);
\draw[dashed,gray] (2,0)--(2,6);
\fill[ink] (0,0) circle (2pt);\fill[ink] (1,3) circle (2pt) node[right] {$(1,3)$};\fill[ink] (2,6) circle (2pt) node[right] {$(2,6)$};
\node at (2,-1.35) {Multiplication using the origin};
\end{scope}
\end{tikzpicture}
\caption{For inputs $a=2,b=3$, the line through $(a,b)$ in direction $(1,-1)$ meets the horizontal axis at the sum. The line through the origin and $(1,b)$ has height $ab$ above $a$. Their projective incidences remain valid over the Gaussian and Eisenstein integers.}
\end{figure}

The determinant description that proves this result works on three different projective manifolds.
\begin{center}\small\begin{tabularx}{\linewidth}{@{}p{.38\linewidth}X@{}}\toprule
Source & Full algebraic triple-degree array, up to the nonnegative integral multiplicity on each row\\\midrule
Beauville's rigid Calabi--Yau threefold & $9|\det M|^2$, with three Eisenstein columns (Theorem~\ref{thm:beauville}).\\
Resolved quartic scalar quotient of $E^3$ & $16|\det M|^2$, with three Gaussian columns (Theorem~\ref{thm:arrays}).\\
A spin threefold with ample canonical bundle & A fixed multiple of $\sum_{|I|=3}|\det M_I|^2$, with four Gaussian columns (Theorem~\ref{thm:spin}).\\\bottomrule
\end{tabularx}\end{center}
Here $M$ comprises the three rows selected for the degree. The fixed unit, zero and numerical tests use a single source and a fixed list of target projections for each $S$. We give the coordinate and incidence arguments first on the Gaussian quotient. They apply to the Calabi--Yau model in Section~\ref{sec:beauville}. Section~\ref{sec:complete} proves the full-array decision.
\begin{theorem}\label{thm:gaussianhalting}
A smooth simply connected projective threefold $Y$ satisfies the same prescribed-sublist assertion as in Theorem~\ref{thm:unmarked} with constants $0,16$ and $16n^2$. Its continuous single-triple degrees are $16\Z$ and its holomorphic single-triple degrees are $16\Z_{\ge0}$.
\end{theorem}

\section{The quotient and its sphere classes}
Let $E:y^2=x^3-x$ and let $i$ act on it by $(x,y)\mapsto(-x,iy)$. Analytically $E=\C/\G$ up to homothety. Let $A=E^3$ with the scalar action of $G=\langle i\rangle$. Blow up $A$ at $A[2]$, and let $Y$ be the quotient of the resulting $\widetilde A$ by $G$. Write $b:\widetilde A\to A$ for the blowup, $q:\widetilde A\to Y$ for the finite degree-four quotient. The displayed automorphism is defined over $\Q(i)$. The subgroup,
the centre and the quotient descend to $\Q$ since conjugation inverts
the generator.

The stabilizer at an exceptional center has order two or four and acts by a scalar on all three tangent coordinates. On the blowup it fixes the exceptional plane and acts by its scalar on the normal coordinate. Raising that coordinate to the stabilizer order gives smooth local quotient charts. Away from the exceptional planes the action is free. Hence $Y$ is smooth and projective. Its simply connectedness can also be read in these charts. Put $\Lambda=\G^3$. Removing the lifts of $A[2]$ from $\C^3$ leaves a simply connected space, and the quotient smooth open has deck group $\Lambda\rtimes G$. Each exceptional plane fills a lens-space boundary by a disk bundle over $\PP^2$. Van Kampen kills the local stabilizer. For every $\lambda\in\Lambda$, the transformation $z\mapsto iz+\lambda$ fixes $(1-i)^{-1}\lambda$ above a center. All such transformations are killed, including $z\mapsto iz$, and their products with its inverse give every translation.

For a nonzero Gaussian row $v=(v_1,v_2,v_3)$ let $s_v:A\to E$ have value $\sum v_jx_j$. It descends to a morphism
\[
 \pi_v:Y\longrightarrow E/G\simeq\PP^1 ,
 \qquad D_v=c_1(\pi_v^*\OO(1)).
\]
Indeed the invariant coordinate $x^2$ on $E$ has degree four and identifies the quotient with $\PP^1$ over $\Q(i)$. Write $\omega$ for the positive generator of $H^2(E;\Z)$, so $q^*D_v=4b^*s_v^*\omega$. A row is primitive if its entries generate the unit ideal of $\G$.

\begin{lemma}\label{lem:directions}
Every nonzero rational square-zero class on $Y$ is proportional to a $D_v$ for a primitive Gaussian row $v$. Each $D_v$ with $v$ primitive has integral evaluation one on a holomorphic rational curve. Consequently an integral class on one of these lines has the form $mD_v$ in rational cohomology, with $m\in\Z$. If it is pulled back from $\OO(1)$ by a holomorphic map, then $m\ge0$.
\end{lemma}
\begin{proof}
Rational pullback by $q$ is injective by the push-pull degree identity for oriented closed manifolds. In $H^2(\widetilde A;\Q)$ write the pullback of a square-zero class as $b^*\beta+\sum_pt_p[E_p]$, using the cohomology of a point blowup. The restriction to $E_p=\PP^2$ is $-t_p$ times its hyperplane class. Its square vanishes, hence $t_p=0$. Injectivity of $b^*$ yields $\beta^2=0$, and $G$-invariance of $q^*$ implies $i^*\beta=\beta$. The cohomology of the torus identifies $\beta$ with a rational alternating form on $\Lambda\otimes\Q$. A nonzero alternating form has vanishing square precisely when its rank is two, by its elementary normal form. Its kernel is then a four-dimensional rational subspace invariant under multiplication by $i$. Equivalently it is a hyperplane in $\Q(i)^3$. Since $\G$ is a principal ideal domain, a primitive Gaussian row $v$ defines that hyperplane. Both $\beta$ and $s_v^*\omega$ are induced by alternating forms on the same two-dimensional rational quotient, and hence are proportional. The displayed pullback formula and injectivity give the assertion on $Y$.

Choose a Gaussian column $w$ with $vw=1$. It gives a map $E\to A$ that is a section of $s_v$. It lifts to the blowup: the pullback of the ideal of the finite center to the smooth curve is invertible. Equivariance gives a morphism $j_w:E/G\to Y$ with $\pi_v j_w$ the identity. Thus $j_w^*D_v$ has degree one. Evaluating the original integral class on this curve gives $m\in\Z$; a holomorphic composite $\PP^1\to\PP^1$ has nonnegative degree.
\end{proof}

The threefold has $b_2=45$, $b_3=0$ and $\chi(\OO_Y)=1$. Indeed rational cohomology of a finite quotient equals invariant rational cohomology, as follows by equivariant triangulation, barycentric subdivision and averaging of cochains. The scalar $i$ acts on $H^{a,b}(A)$ by $i^{a-b}$, so in dimension three only diagonal types survive. The blowup adds diagonal classes and permutes them in the center orbits. Among the $64$ points of $A[2]$, eight are fixed by $i$ and the remaining $56$ form $28$ pairs, giving $9+36=45$ in degree two. At a center with stabilizer of order four the exceptional plane in $Y$ has normal line bundle $\OO(-4)$. Adjunction gives $K_Y|_{\PP^2}=\OO(1)$, so $Y$ is nonspin.

\begin{theorem}\label{thm:arrays}
For each $r$, the full continuous joint degree arrays on $Y$ are precisely
\[
             d_{abc}=16m_a m_b m_c\,\NR\det(v_a,v_b,v_c)
                  \qquad(1\le a<b<c\le r)
\]
where $v_j\in\G^3$ are primitive rows, $m_j\in\Z$, and $\NR(z)=z\bar z$. The holomorphic arrays are precisely those obtained with $m_j\ge0$. Every latter array has a representative defined over $\Q(i)$. In particular the two entire sets agree after taking entrywise absolute values.
\end{theorem}
\begin{proof}
Any pullback of the sphere generator squares to zero. Apply Lemma~\ref{lem:directions} to each nonzero rational class and use $m_j=0$ for a rationally zero class. The map $A\to E^3$ with the three indicated rows has topological degree $\NR\det(v_a,v_b,v_c)$: a nonsingular complex integral matrix has that index on the Gaussian lattice, and a singular one has lower-dimensional image. Pulling the three classes to $\widetilde A$ multiplies the three factors on $A$ by four, and integration over $Y$ divides the result by four. This yields $4^3/4=16$. Conversely compose each $\pi_{v_j}$ with a projective-line map of degree $m_j$. Continuous maps allow every integer, and a nonnegative degree is realized by a morphism over $\Q(i)$, including constants. Taking the three coordinate rows and arbitrary degree on the first factor proves the single-triple assertions.
\end{proof}

\section{Integral coordinates from degrees}
Choose homogeneous row coordinates for the projective plane over $\Q(i)$. A degree zero will impose collinearity, and a degree sixteen will turn a homogeneous coordinate into a Gaussian unit. Rows receive distinct labels even when their points coincide. Let $H,V,O$ be three frame labels, required to have degree sixteen together. Theorem~\ref{thm:arrays} shows that their multiplicities have absolute value one, and that the three primitive rows form a Gaussian unimodular basis. In this basis take
\[
                    H=(1,0,0),\quad V=(0,1,0),\quad O=(0,0,1).
\]
Every new affine label $P$ is required to have $d_{HVP}=16$. Its multiplicity then has absolute value one, and its last coordinate is a unit. It has a unique representative $(x,y,1)$ up to the normalization of the frame, with $x,y\in\G$. Zeros of degrees of triples of such labels express precisely collinearity. For decoding only the absolute values of prescribed degrees are needed; all positive requirements in a valid construction are realized with multiplicities one.

Add a frame label $D$, affine by the preceding rule, and require $d_{HOD}=d_{VOD}=16$. Now its first and second affine coordinates are units. By residual rescaling of the first and second coordinate axes, take $D=(1,1,1)$. Place $X_1$ on the horizontal axis $HO$ and the vertical line $VD$, and $Y_1$ on $VO$ and $HD$. These constraints make $X_1=(1,0,1)$ and $Y_1=(0,1,1)$. They also enforce coplanarity by collinearities alone: $X_1$ lies on $HO$ and $D$ lies on $VX_1$. Place a label $J$ on the line at infinity $HV$ and on the line $X_1Y_1$, requiring $d_{VOJ}=16$. It then represents the direction $(1,-1,0)$ with unit multiplicity. For each scalar variable $a$ use an affine label $P(a)=(a,0,1)$ constrained to the line $HO$. Its readout is
\[
                           |d_{VO,P(a)}|=16\NR(a).
\]

\begin{proposition}\label{prop:gates}
Every finite system of integer-coefficient polynomial equations over $\G$ can be imposed on the scalar labels by a finite list of degree-zero and degree-sixteen constraints. Each solution over $\G$ gives primitive Gaussian rows of multiplicity one satisfying all constraints. Every continuous solution gives a scalar solution of the original equations.
\end{proposition}
\begin{proof}
The point on the $y$-axis corresponding to $b$ is recovered from $P(b)$ by the line with direction $J$: its intersection with $VO$ is $(0,b,1)$. From two axis points form $(a,b,1)$ as the intersection of the vertical through $P(a)$ and the horizontal through $(0,b,1)$. Each operation uses incidences of three labels, and each finite auxiliary point receives the same affine unit test. For addition impose that $(a,b,1)$, $J$ and $P(c)$ are collinear. This is precisely $c=a+b$. For multiplication require the collinearity of $O$, $(1,b,1)$ and $(a,c,1)$. Its determinant is $c-ab$, including when either input is zero. Equality on the horizontal axis is imposed by collinearity with $V$. Constants zero and one come from the frame, and signed coefficients can be moved to opposite sides or introduced by addition. Thus a finite circuit of additions and multiplications is realized with no division by a variable and no exceptional inputs. Repeated occurrences can be assigned distinct labels and equated. The affine normalizations exclude unwanted points at infinity. Conversely, the indicated coordinates on any satisfying circuit recover all its Gaussian values.
\end{proof}

\begin{center}\small\begin{tabularx}{\linewidth}{@{}p{.21\linewidth}p{.40\linewidth}X@{}}\toprule
Operation & Collinear points or direction & Determinant equation\\\midrule
Move to $y$-axis & $(b,0),(0,c)$ in direction $(1,-1)$ & $c=b$\\
Addition & $(a,b),(c,0)$ in direction $(1,-1)$ & $c=a+b$\\
Multiplication & $(0,0),(1,b),(a,c)$ & $c=ab$\\\bottomrule
\end{tabularx}\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:gaussianhalting}]
Denef's theorem \cite{denef} gives an integer-coefficient polynomial system defining the ordinary integers as a Diophantine subset of $\G$. The Davis--Putnam--Robinson--Matiyasevich theorem \cite{mati} expresses membership in any fixed computably enumerable $S\subseteq\N$ by an existential system in the nonnegative integers. To interpret it in $\G$, impose Denef's predicate on all integer variables, and express nonnegativity as a sum of four squares of ordinary integers. Give the readout variable $a$ the same nonnegativity constraint. The resulting fixed finite system over $\G$ has a solution at $a$ precisely when $a$ is an ordinary nonnegative integer in $S$.

Apply Proposition~\ref{prop:gates}, using a fresh affine scalar label for the readout, and prescribe $d_{VO\,P(a)}=16n^2$. Any continuous solution gives $a\ge0$ in $\Z$ and $a^2=n^2$, hence $a=n\in S$. If $n\in S$, the Gaussian solution gives primitive rows with unit multiplicities and Theorem~\ref{thm:arrays} gives simultaneous morphisms over $\Q(i)$ with precisely the prescribed entries. Finally the full arrays have an effective enumeration by integer multiplicities and primitive Gaussian rows. Projecting this enumeration shows membership in any fixed sublist is computably enumerable. Taking a many-one complete $S$ proves the last assertion. The integral-coordinate refinement at the end of the proof of Theorem~\ref{thm:beauville} applies with $i$ in place of $\zeta$. It gives affirmative witnesses over $\Q$.
\end{proof}

\section{Beauville's rigid Calabi--Yau threefold}\label{sec:beauville}
Let $E_3$ be the elliptic curve $y^2=x^3+1$, let $\zeta$ be a primitive cube root of unity, and write $R=\mathbb Z[\zeta]$. The diagonal automorphism acts on $E_3^3$ by $(x,y)\mapsto(\zeta x,y)$ in each factor. Let $Z$ be the resolution obtained by blowing up the fixed points upstairs and taking the quotient. This is Beauville's rigid Calabi--Yau threefold. Filippini and Garbagnati compute its cohomology and the trilinear intersection form on its Picard group \cite{beauvillefg}. We use the cubic to determine the possible degrees of maps and the decision problem for prescribing some of them.

\begin{theorem}\label{thm:beauville}
For every $s$, the absolute triple-degree arrays of all continuous maps $Z(\mathbb C)\to(\mathbb P^1(\mathbb C))^s$ are precisely the arrays of morphisms over $\mathbb Q(\zeta)$. They are precisely
\[
  d_{ijk}=9 b_i b_j b_k\, N\!\left(\det(v_i,v_j,v_k)\right),
 \quad v_j\in R^3\text{ primitive},\quad b_j\in\mathbb Z_{\ge0},
\]
where $N(z)=z\bar z$. In particular the ordinary signed degrees to $(\mathbb P^1)^3$ are $9\mathbb Z$, and the algebraic degrees are $9\mathbb Z_{\ge0}$.

For every computably enumerable subset $U\subseteq\mathbb Z_{\ge0}$ there are a fixed $s$ and a fixed list of triple degrees with entries $0,9$ and one entry $9t^2$ such that a map with those prescribed degrees exists precisely when $t\in U$. The same answer holds for continuous maps, complex morphisms and morphisms over $\mathbb Q$, on the rational model just described. In particular the question is computably enumerable complete for a fixed choice of $s$ and of the list.
\end{theorem}
\begin{proof}
There are $3^3=27$ fixed points, each with scalar action on three tangent coordinates. Each exceptional divisor in the resolution is a plane of normal bundle $\mathcal O(-3)$. The invariant volume form extends without zeros: on the blowup chart $(s,su,sv)$ the original volume form is a unit times $s^2ds\wedge du\wedge dv$, and the invariant coordinate is $s^3$. The local and global covering-space argument above kills the full affine deck group. Indeed every transformation with linear part $\zeta$ has a fixed point and the translations are products of such transformations and their inverses. Thus $Z$ is simply connected. The scalar action fixes no forms of type $(2,0)$ or $(2,1)$ on $E_3^3$. The blowups at points add only diagonal classes and the finite quotient takes the invariant rational cohomology, giving $h^{2,1}=0$ and $h^{1,1}=9+27=36$.

For a continuous map to a sphere, restrict the square of its pullback class to the exceptional planes. Each exceptional coefficient must vanish, because the square of $c_1(\mathcal O(-3))$ is nonzero there and the inherited classes restrict to zero. On $E_3^3$ the inherited class is a rational alternating two-form stable under $\zeta$ and with square zero. A nonzero such form has rank two and its radical is a hyperplane over $\mathbb Q(\zeta)$ in the three-dimensional CM vector space. Since $R$ is Euclidean, the hyperplane is the kernel of a primitive row $v$ in $R^3$. On the two-dimensional rational quotient all alternating two-forms are proportional. Thus the original class is rationally proportional to the hyperplane class of the pencil $p_v$ induced from $E_3^3\to E_3\to E_3/\mu_3=\mathbb P^1$. Choosing a column $w$ with $vw=1$ gives degree one on the strict transform of the quotient elliptic curve for $w$. This makes the proportionality factor integral for an integral pullback. Taking $|b|$ in each row and using a self-map of $\mathbb P^1$ realizes every absolute continuous array. Conversely reversed sphere orientations produce all the permitted signs. Three independent rows induce an isogeny of degree $N(\det)$ upstairs. The three target elliptic quotients contribute $3^3$, while the simultaneous quotient divides by three, giving the constant nine. Dependent rows give zero. Taking coordinate rows with arbitrary self-map degree in one factor also proves the assertion about ordinary degrees.

For the projective arithmetic use the two tests $d=0$ for dependence and $d=9$ for unimodularity, precisely as in the Gaussian calculation above. A triple with $d=9$ has all absolute scalars one and determinant an Eisenstein unit. In using the norm test below the integer predicate and the four-square
condition are imposed first. The frame and affine operations are defined using only these tests. The determinant recording a parameter $z$ has norm $N(z)$. Use a Diophantine definition of the embedded integers in $R$ (for example \cite{denef,kp}), followed by a sum of four squares of such integers to impose nonnegativity. For such a nonnegative integer $z$, $N(z)=t^2$ forces $z=t$ for $t\ge0$. A fixed integral equation for $U$ gives the claimed fixed list.

We give the descent of positive witnesses explicitly. Write an existential polynomial system defining $\mathbb Z\subset R$ as $P_j(x,y)=0$ with coefficients in $R$. Substitute $y=a+\zeta b$ componentwise, expand using $\zeta^2+\zeta+1=0$, and impose both integer-coefficient polynomial equations $R_j(x,a,b)=I_j(x,a,b)=0$ from the expansion $P_j=R_j+\zeta I_j$. Their validity over $R$ implies the original equations by recombination. If $x$ is an ordinary integer, any witness $y$ in $R$ has ordinary integer coordinates $a,b$ and gives a solution of the split system in ordinary integers. Hence the entire affirmative incidence configuration, including the auxiliary arithmetic, can be chosen with integer coordinates in the standard frame. Its primitive integer rows remain primitive over $R$, and ordinary unimodular completions give the calibration triples. The diagonal group scheme, its fixed locus and its quotient resolution descend to $\mathbb Q$. For integer rows the addition map on $E_3$ descends to the quotient by the rational function $y$ on each target, so the pencils of this configuration are defined over $\mathbb Q$.
\end{proof}

\section{First-order arithmetic of pencils}\label{sec:fol}
A pencil here is a nonconstant morphism $Z_{\mathbb C}\to\mathbb P^1$ with connected geometric generic fibre, taken up to automorphisms of its target. On the set of these pencils consider the two ternary relations that the joint map of three pencils has degree zero or degree nine. These relations use no points, divisors, bases or chosen pencils on $Z$.

\begin{theorem}\label{thm:arithmetic}
The first-order theory of this structure on Beauville's threefold is Turing equivalent to true first-order arithmetic. Its parameter-free positive existential decision problem is computably enumerable complete.
\end{theorem}
\begin{proof}
For every primitive Eisenstein row $v$, $p_v$ has connected geometric generic fibre. Before taking the scalar quotient the three elliptic fibres over a general quotient point are translates of the connected kernel of $E_3^3\to E_3$, and the scalar group permutes these fibres transitively. The resolution is an isomorphism there. Conversely a nonconstant morphism $f$ has pullback class proportional to $D(v)$ by Theorem~\ref{thm:beauville}. Its restriction to a general projective fibre of $p_v$ is numerically trivial, so $f$ is constant there: a morphism from that surface onto a curve would have positive degree on a general ample curve. The section induced from a column $w$ with $vw=1$ gives the factor map explicitly as $f j_w$. On the generic fibre $f=(f j_w) p_v$, hence this equality extends to all of $Z$. Connected geometric generic fibres force this last map to have degree one. Two pencils thus agree precisely when the associated primitive rows are proportional, equivalently when they differ by an Eisenstein unit. Indeed a unit acts on the target elliptic curve and descends to an automorphism of its quotient. Hence the domain is the set of primitive Eisenstein rows modulo units, with the two relations given by determinant zero and determinant a unit.

From a unimodular projective frame the collinearity constructions above define the ring of Eisenstein integers on the affine coordinate axis: each affine point admits the unique representative $[a:0:1]$ when its triple with the two directions at infinity has unit determinant. The addition and multiplication graphs are the displayed incidence constructions. The embedded ordinary integers have the Diophantine definition used above and the nonnegative integers among them are the sums of four squares of ordinary integers. This gives an effective translation of a sentence about $(\mathbb N,+,\times,0,1)$ to a sentence in the two ternary relations. Quantify over the initial frame existentially. Such frames exist, and they are all equivalent: after the first three rows form the standard basis, every coordinate of the fourth is a unit, so diagonal unit changes bring it to $[1:1:1]$. Thus the translation preserves truth, including formulas with arbitrary alternating quantifiers. For a positive existential formula, all the defining graphs and tests used here are positive existential. In particular integer solvability of a polynomial can be reduced to this fragment without any varying numerical degree predicate.

In the other direction, write each Eisenstein entry as a pair of ordinary integers. Primitivity of a row has the Bézout description $v w=1$ for some Eisenstein column. Equivalence of representatives up to multiplication by a unit is decidable, as are the two determinant predicates. Thus any first-order sentence of the pencil structure translates effectively into first-order arithmetic, and its positive existential fragment can be enumerated by enumerating the primitive tuples. Together with the integer Diophantine theorem this proves both assertions. With only equality and the zero-degree predicate, every parameter-free positive existential sentence built from atoms by conjunction, disjunction and existential quantification is true: assign all variables the same pencil. Thus the degree-nine test has a specific role in the positive existential interpretation.
\end{proof}

\begin{corollary}\label{gaussarith}
On the quartic quotient $Y$ the corresponding claims hold for the
two ternary relations of degree zero and sixteen.
\end{corollary}
\begin{proof}
A primitive Gaussian row splits off a copy of $E$ by its section,
so the four translates of the connected kernel above a general
quotient point are permuted transitively. Apply the same factorization
through the section. The resulting rays are primitive Gaussian rows
modulo units. The calibrated frame and Proposition~\ref{prop:gates}
now give the identical two translations with $i$ in place of $\zeta$.
\end{proof}

\begin{proposition}\label{prop:ranktwo}
In the two-column analogue, take primitive Eisenstein pairs modulo units with the two binary predicates that their determinant is zero or a unit. A conjunction of these constraints is satisfiable precisely when, after identifying variables linked by zero determinants or equalities, the graph of unit constraints is four-colorable. With Gaussian pairs the corresponding condition is three-colorability.
\end{proposition}
\begin{proof}
Zero determinant is equality of primitive rays. Reduction modulo $(1-\zeta)$ takes a primitive pair to a point of $\PP^1(\mathbb F_3)$ and sends any unimodular pair of rays to distinct points. These four projective points give a coloring. In the other direction,
\[
 [1:0],\quad [0:1],\quad [1:1],\quad [-\zeta:1]
\]
are pairwise unimodular, since $1+\zeta=-\zeta^2$ is a unit. Realizing the four colors by these representatives solves every unit constraint, including the usual impossibility of a loop. Over the Gaussian integers reduce modulo $(1+i)$ and use the first three displayed rays, now over $\mathbb F_2$. Disjunctions can be treated by taking disjunctive normal form. This gives a decision in the rank-two model for the same positive existential language whose three-column version is complete in Theorem~\ref{thm:arithmetic}.
\end{proof}

\section{A spin threefold of general type}\label{sec:spin}
The equality between absolute continuous multidegrees and algebraic multidegrees persists on a fixed simply connected threefold with ample canonical bundle. The construction below also gives the precise list of allowed arrays.
\begin{theorem}\label{thm:spin}
Put $k=\mathbb Q(i)$. Over $\mathbb Q$ there is a smooth geometrically integral projective threefold $V$ with simply connected complex points and ample canonical bundle divisible by two. There is a fixed $c>0$ such that for every $s$ the absolute triple-degree arrays of continuous maps $V(\mathbb C)\to(\mathbb P^1(\mathbb C))^s$ are precisely the triple-degree arrays of morphisms over $k$. Their entries are
\[
 c\, b_i b_j b_k\!\sum_{|I|=3}|\det M_{ijk,I}|^2 .
\]
Here each row $v_j$ is a primitive Gaussian vector in $\mathbb Z[i]^4$, $M_{ijk,I}$ is the submatrix on the three displayed rows and the three columns $I$, and $b_j$ is a nonnegative integer, with zero giving a constant factor. On this same $V$ a fixed list of triple-degree conditions, with constants zero and $c$ and a single varying entry $ct^2$, has a computably enumerable complete set of nonnegative inputs. The affirmative prescribed inputs admit morphisms over $\mathbb Q$, also when the prescribed values are interpreted as signed continuous degrees.
\end{theorem}
\begin{proof}
Use the same CM curve $E$ as above, let $A=E^4$ and resolve $A/\mu_4$ by blowing up the points with nontrivial stabilizer before taking the quotient. All stabilizers act by scalars of order two or four. In each resolution chart the exceptional divisor $F_j$ has normal line of degree $-d_j$ on lines, where $d_j$ is that stabilizer order. Denote the smooth resolution by $B$. The simple-connectivity proof in dimension three works in dimension four: the affine deck group is $\Lambda\rtimes\mu_4$, and every affine transformation with linear part $i$ has a fixed point, since $1-i$ is invertible over $\mathbb C$. Killing the local stabilizers kills the scalar group and all translations.

For each Gaussian row $v$ let $p_v:B\to E/\mu_4\simeq\mathbb P^1$ be the quotient pencil, and put $D(v)=c_1(p_v^*\mathcal O(1))$, $P=\sum_{j=1}^4D(e_j)$. On $A$ its pullback is four times the product polarization. It is ample on the singular quotient, and $H=aP-\sum F_j$ is ample on $B$ for sufficiently large $a$, because $-\sum F_j$ is relatively ample on the exceptional fibres. The scalar action preserves the holomorphic volume form on $A$ since $i^4=1$. Thus $K_B$ is supported modulo linear equivalence on the exceptional locus. The exceptional sum and the four coordinate pencils are invariant under Galois descent and defined over $\mathbb Q$: the quartic scalar subgroup is stable under conjugation and the coordinate quotient function is $x^2$. Thus $B,H$ and $K_B$ have rational models. For large $m$ take a smooth geometrically integral member $V\in|2mH-K_B|$ over $\mathbb Q$ by Bertini and infinitude of the ground field. Bertini, adjunction and Lefschetz give $K_V=2mH|_V$, simple connectivity, and the integral isomorphisms on $H^2$ and $H_2$ with $B$. Modulo the exceptional divisors $[V]=lP$, with $l=2ma$.

Pull a rational degree-two class on $B$ to the blown-up abelian fourfold. Transfer gives injectivity and identifies the image with the invariant subspace; the blowup formula splits off the exceptional classes. On $H^2(A;\mathbb Q)$, scalar $i$ has eigenvalue $-1$ on types $(2,0)$ and $(0,2)$, so its real invariants are precisely the Hermitian forms on $\mathbb C^4$. Rational invariant forms correspond to Hermitian matrices over $\mathbb Q(i)$ using the product polarization, normalized here by $D(v)\leftrightarrow v^*v$ for rows $v$. Indeed the pullback of $D(v)$ is four times the alternating form induced from $E$ by $v$, and the $v^*v$ with Gaussian $v$ span that rational Hermitian space. The inherited classes restrict trivially to every exceptional divisor. Pairing the square of a class on $V$ with $F_j$ isolates the square of its exceptional coefficient times $\int_{F_j}(F_j|_{F_j})^2[V|_{F_j}]>0$. Thus a square-zero class has no exceptional component.

On inherited Hermitian classes the cubic intersection form is a positive constant times the third elementary symmetric function $e_3(S)$ of the eigenvalues of the Hermitian matrix $S$: the fourth-power polynomial on $A$ is a positive multiple of $\det S$, and polarization against $P$ contracts one slot with the identity. This identity follows as well by diagonalizing a real Hermitian form and expanding its exterior powers in unitary coordinates. A square-zero class forces every derivative of this cubic to vanish. Diagonalize over $\mathbb C$ by a unitary change. Summing the four eigenvalue derivatives gives $2e_2=0$, and then their individual vanishing gives $\lambda_j(\sum_h\lambda_h-\lambda_j)=0$. At most one eigenvalue is nonzero. Conversely every rank-one direction is a pencil direction. For a rational Hermitian rank-one matrix its row space is a line over $\mathbb Q(i)$; select a primitive integral row $v$ on it. Hermitian symmetry makes the scalar multiplying $v^*v$ rational and real.

This rational scalar is an integer for any integral pullback from the sphere. Since the Gaussian integers are a principal ideal domain, choose a Gaussian column $w$ with $vw=1$. The strict transform of the image of $E_w/\mu_4$ in $B$ is an integral two-cycle on which $D(v)$ has degree one: on its normalization the composite is induced by $vw=1$ on $E$. Transport its class to $V$ by integral Lefschetz. Evaluation gives integrality of the scalar. Thus each continuous factor has class, modulo torsion, of the form $dD(v)$ for some signed integer $d$, or has rational class zero. For a holomorphic pullback the scalar is nonnegative, since pairing a nonzero effective pullback divisor with the square of an ample class is positive, as it is for $D(v)|_V$. All nonnegative multiples occur by composing the pencil with a self-map of $\mathbb P^1$ over $k$. Torsion is invisible in the triple products.

Four quotient pencils on $A$ have joint degree $4^4|\det M|^2$. Finite quotient by the scalar group divides this by four, while a dependent set of rows contributes zero. Inserting the extra factor $lP$ gives the displayed array with $c=64l$. Taking absolute values of continuous degrees amounts to taking $|d|$ on each row. In particular every realized nonnegative partial prescription on continuous degrees has an algebraic solution to the same prescription.

For the arithmetic test, calibrate the first three primitive rows by degree $c$. The sum of squared absolute Gaussian minors must be one, so only one minor is a unit and all others vanish. These rows form a unimodular Gaussian basis in a coordinate three-plane, by their Plücker coordinates. All other points used in the arithmetic are required to lie in that plane. For a point $V'$ this amounts to finding a point $U'$ on the line through the first two frame points such that $U',V'$ and the third frame point are collinear. All points are calibrated by some degree-$c$ triple using auxiliary pencils, which eliminates zero classes and multipliers of absolute value larger than one. Every primitive vector in the plane extends to a unimodular triple there. In plane coordinates the sum of squared minors is the squared absolute value of a single determinant, so the affine Gaussian arithmetic and the single numerical parameter in the preceding construction apply. The coefficient-splitting argument of Theorem~\ref{thm:beauville} gives integral rows in affirmative instances. For the auxiliary incidences above, a primitive integral direction on the line at infinity exists by clearing denominators in the rational intersections. Each primitive integral row extends to a unimodular integer triple in the coordinate plane. The corresponding pencils on $V$ are defined over $\mathbb Q$.
\end{proof}

\begin{corollary}\label{cor:rational}
On the rational models of $Z,Y$ and $V$, the full arrays of morphisms over $\Q$ are given by their respective formulas with \emph{primitive ordinary integer rows} and nonnegative multiplicities. Thus on $Z$ the entries are nine times the corresponding products of multiplicities and squared integer determinants.
\end{corollary}
\begin{proof}
For a nonconstant morphism over $\Q$, its pullback line bundle is defined over $\Q$. Over $\C$ the preceding proofs give its numerical divisor class as $bD(v)$ with $b>0$. Complex conjugation on algebraic divisors sends $D(v)$ to $D(\bar v)$, since it acts on the complex multiplication coefficients by their imaginary quadratic conjugation and leaves the model and the quotient pencil invariant. Numerical equivalence is preserved, so their rank-one row directions agree by the cohomological calculation. All ratios of the coordinates of $v$ to a nonzero coordinate are rational. This projective row therefore has a primitive ordinary integer representative. Its entries generate the unit ideal even over the imaginary quadratic ring; hence it agrees up to a unit with the primitive row $v$. Conversely the corresponding addition map with ordinary integer coefficients is defined over $\Q$, as are the curve quotient function and the postcomposition of any nonnegative degree. Taking the whole tuple gives the assertion.
\end{proof}

\section{The complete array is decidable}\label{sec:complete}
\begin{proposition}\label{prop:complete}
For the scalar quotients in Theorems~\ref{thm:arrays} and~\ref{thm:beauville}, membership in the full degree array is decidable, uniformly in its size. This holds both for signed continuous degrees and for algebraic degrees over the indicated CM field. It also holds for the four-column arrays on the threefold of Theorem~\ref{thm:spin} and for the rational algebraic arrays in Corollary~\ref{cor:rational}.
\end{proposition}
\begin{proof}
First work with three-column rows over the Gaussian or Eisenstein integers, dividing by the fixed coefficient of the array. The zero array is attained. Otherwise choose a nonzero base triple $(1,2,3)$, after relabelling. Its absolute prescribed value bounds each of its three nonzero scalar multiplicities and the norm of the determinant of its row matrix $B$. There are finitely many invertible integral $B$ up to unimodular column transformations under this bound, effectively enumerable by column Hermite normal form over the Euclidean ring. Equivalently their column lattices have index bounded by that norm; a lattice of index $d$ contains $d$ times the full lattice. The column transformations preserve all determinant norms and row primitivity. Enumerate the base scalars and these representatives.

For any further row, its three entries with pairs of base rows give bounds on the norms of the three determinants obtained by replacing each base row by the new row. If the three outputs vanish, the new multiplicity must be zero since the three base rows are independent and the new row is primitive. All entries using that row must then vanish. Otherwise its absolute nonzero multiplicity is bounded by any nonzero such entry. An imaginary quadratic integer ring has only finitely many elements of bounded norm. Enumerate the three replacement determinants and use Cramer's rule to recover every possible row. Check integrality, primitivity and then all entries for the finitely many survivors. Enumerate scalar signs in the continuous case.

For the four-column formula, row multiplicities equal to zero may be discarded. More precisely any label absent from all nonzero entries can be given multiplicity zero, and for each remaining label a nonzero entry bounds its absolute multiplicity. Separate according to whether the nonzero rows have rank three or four. In rank three a nonzero base triple has a Gaussian exterior product in $\bigwedge^3\G^4$ of bounded norm, giving finitely many choices of its three-plane. The plane lattice is saturated, so its basis extends to an ambient
basis over the principal ideal domain. In particular ambient primitivity
is equivalent to primitivity in the plane. Compute a lattice basis for the intersection of each such plane with $\G^4$. In that basis the squared norm of a triple exterior product is a fixed positive integer times the norm of its three-by-three determinant. The preceding algorithm applies, including testing primitivity in the ambient lattice.

In rank four enumerate a choice of four independent rows and their nonzero multiplicities. Each coordinate of each of their four triple exterior products has bounded norm, by the corresponding specified entry. Thus the adjugate of their four-by-four matrix has only finitely many possible values. Its determinant is the cube of the determinant of the original matrix. Enumerate the at most three roots in $\Q(i)$ and recover the matrix by inversion. With this basis fixed, the exterior products of any new row with all base pairs likewise have bounded coordinates. They determine the row by linear algebra: its differences would have to lie in the intersection of all the two-planes generated by base pairs, which is zero. Enumeration and verification finish the decision. Rank below three gives the zero array already treated. For the rational algebraic arrays apply the same algorithms over $\Z$, using ordinary Hermite normal form and squared integer minors.
\end{proof}

\section{How much of an array suffices?}
Call a list of triples \emph{anchored} if it specifies a distinguished
nonzero triple and every triple obtained by replacing one member of
that triple by any other label. It may specify further entries.

\begin{theorem}\label{star}
With binary encoding, full-array membership in Proposition~\ref{prop:complete}
belongs to $\mathrm{NP}$. For either three-column source the same upper
bound holds for anchored lists. On Beauville's threefold, anchored-list
membership is $\mathrm{NP}$-complete for continuous maps and for complex
morphisms, even with all specified degrees in $\{9,27\}$.
\end{theorem}
\begin{proof}
Let $M$ bound the absolute specified entries, with $M\ge2$. In three columns,
the base scalar factors have absolute value at most $M$. A further label
either has a nonzero replacement, giving the same bound, or has zero
multiplicity. In the latter case use a coordinate row. The column lattice
of the base contains $d$ times the full lattice with $d\le M$, its
additive index. A triangular Hermite basis has entries of size $O(M)$,
since the diagonal factors divide $d$ and the residues are bounded by
the corresponding moduli. Determinants replacing one row have modulus
at most $\sqrt M$. Cramer's rule in this basis therefore bounds all
row entries by a fixed power of $M$.

For a full array in four columns use the same deletion of inactive labels
as in Proposition~\ref{prop:complete}. In rank four the adjugate has
entries bounded by $\sqrt M$. Its inverse times the determinant of the
base has polynomially bounded entries by the cofactor formula, since
nonzero integral determinants have modulus at least one. The remaining
rows solve injective linear systems of fixed size with polynomially
bounded integral coefficients and right sides. Their entries satisfy
the same kind of bound.

In rank three a primitive normal covector can be taken with entries of
modulus at most $\sqrt M$ by dividing the signed base minors by their
gcd. Delete a coordinate whose normal entry $a$ is nonzero. The projection
of the plane lattice contains $a$ times the full three-column lattice.
Triangular reduction gives a basis of polynomial size, and solving for
the deleted coordinate preserves that bound. The exterior norm factor
in this basis is an integer at least one. Apply the three-column argument
within the plane and lift back. These bounds work over $\Z$ as well.
Thus a polynomial number of bits certifies feasibility by the row,
primitivity and multiplicity tests.

For hardness take a graph and prescribe degree nine on a frame $H,V,O$
and every one-row replacement. After basis and unit changes, each vertex
has a row $(x_v,y_v,1)$ with $x_v,y_v$ Eisenstein units. For an edge
$vw$ prescribe $d_{Hvw}=27$. In absolute value this gives
\[
 N(y_v-y_w)=3.
\]
On the regular hexagon of units the allowed pairs form two disjoint
triangles, namely the two cosets of $\{1,\zeta,\zeta^2\}$.
A solution therefore gives a three-colouring. Conversely take those
three roots as colours, all $x_v=1$, and all multiplicities one.
These are morphisms over $\Q(\zeta)$ and realize the positive signed
entries as well. Graph three-colourability is NP-complete \cite{gjs}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05]
\foreach \a/\t in {0/1,120/\zeta,240/\zeta^2}{
 \draw[lagoon,very thick] (\a:1.04)--(\a+120:1.04);
 \draw[ochre,dashed,thick] (\a+180:1.04)--(\a+300:1.04);
 \fill[lagoon] (\a:1.04) circle(2pt) node at (\a:1.45) {$\t$};
 \fill[ochre] (\a+180:1.04) circle(2pt) node at (\a+180:1.51) {$-\t$};}
\node[align=left] at (6.15,0) {$H=(1,0,0),\quad P_v=(x_v,y_v,1)$\\[6pt]
$|d_{Hvw}|=9\,|y_v-y_w|^2$\\[6pt]
$\begin{array}{c|rrrr}\text{angular separation}&0&\pi/3&2\pi/3&\pi\\\hline
\text{degree magnitude}&0&9&27&36\end{array}$};
\end{tikzpicture}
\caption{The two triangles are the two components of the allowed-pair graph.
A crossing of two segments carries no vertex.}
\end{figure}

\subsection{Only zero and the least positive degree}
The two triangles above use the extra degree $27$. A different encoding needs only two values and works over all the ground fields.

\begin{theorem}\label{sign}
Let $c_0$ be $9,16,c$ on $Z,Y,V$ respectively. Anchored lists with every prescribed entry in $\{0,c_0\}$ give an $\mathrm{NP}$-complete problem on each source. This holds separately for continuous maps, complex morphisms and morphisms over $\Q$.
\end{theorem}
\begin{proof}
In three columns use Theorem~\ref{star}. In four columns the anchor has just one nonzero minor, a unit. Permute the axes so the three rows have zero last coordinate. The first three columns form a unimodular matrix $B$. A replacement by $(z,t)$ has squared minor sum
\[
 |(zB^{-1})_i|^2+|t|^2\|b_j\wedge b_k\|^2
 \qquad (\{i,j,k\}=\{1,2,3\}),
\]
where $b_j$ are the original rows. Here and below a squared exterior norm is the sum of the squared moduli of the coordinates. An inactive row can be deleted. Every other row has a nonzero replacement and therefore has multiplicity of absolute value one. If $t\ne0$, all three exterior norms of pairs of base rows must be one, $t$ is a unit and $z=0$. The rows of the cofactor matrix of $B$ are then distinct coordinate directions times units. Thus $B$ is itself monomial with unit entries. If all $t$ vanish we may change basis within the three-plane. In either case a standard anchor suffices and the remaining coordinates are zero or units. This is a polynomial certificate also in four columns. In the rational case use the ordinary integer description in Corollary~\ref{cor:rational}.

We give a sign $s\in\{1,-1\}$ the affine point $P(s)=(s,0,1)$ in the plane of the three axes $H,V,O$. In this proof $V$ in a row formula denotes the vertical point at infinity. Each row introduced below has prescribed coordinates either zero or of modulus one, enforced by the three one-row replacements. All rows with some prescribed zero are in the anchor plane by the displayed formula. Each other row will be on a line determined by two distinct points already in that plane. Thus even in four columns, collinearity and the indicated coordinate tests suffice. Set the units on the two axes by choosing $P(1)$ and $Q(1)=(0,1,1)$. An occurrence of an already used point can always be copied with a fresh label by the same defining incidences, or by identifying a scalar on the horizontal axis through a zero determinant with the vertical direction.

Initially $s$ is a unit. Use the direction $J$ of $P(1)Q(1)$ to transfer it to $Q(s)=(0,s,1)$. As in Proposition~\ref{prop:gates}, form $(1,s,1)$ and $(s,1,1)$ by intersecting horizontal and vertical lines. Collinearity of these two points with $O$ gives $s^2=1$. To obtain the negative, transfer $P(s)$ to the vertical axis along the direction of the line from $O$ to $(1,1,1)$, giving $Q(-s)$, and transfer back along $J$. All auxiliary rows have a fixed pattern of zeros and units independent of the sign. The two directions at infinity are specified by additionally requiring incidence with $HV$.

For three signed literals $s,t,u$ impose degree $c_0$ on the rows
\[
                    (s,1,0),\qquad (t,0,1),\qquad(-u,1,1).
\]
The first is the point at infinity of the line $Q(-1)P(s)$ and the third is given by the intersection construction. Their determinant is $-s-t-u$. Its squared modulus is one precisely when the three signs are not all equal.

For each vertex of a graph choose three signs. With $1$ denoting true, require at most one true sign by testing each pair together with $1$. Require at least one by testing $(s,t,h)$ and $(-h,u,-1)$ for a fresh sign $h$. If $s=t$ the first test forces $h=-s$, and otherwise either sign works there. The two tests together thus exclude just three false signs. For each edge forbid simultaneous truth of corresponding signs by the same pair test. The resulting conjunction holds precisely for three-colourable graphs. It has polynomial length and uses only the two prescribed degrees. Every true assignment uses ordinary integer rows of multiplicity one, hence gives morphisms over $\Q$. Conversely the zero and unit constraints recover the signs even from absolute continuous degrees. This proves the theorem.
\end{proof}

\section{A change of complexity with one missing family}
\begin{theorem}\label{almost}
On Beauville's threefold, anchored-list membership remains NP-complete
for continuous maps and complex morphisms if all missing entries
contain a fixed label, and all prescribed entries are $0,9,27$.
The proportion of missing entries may tend to zero.
\end{theorem}
\begin{proof}
In the reduction of Theorem~\ref{star} require the vertex rows to
be $(0,y_v,1)$. This uses $d_{VOv}=0$ and $d_{HOv}=d_{HVv}=9$.
Now all triples avoiding $H$ have degree zero. Among those containing
$H$, leave only the nonedge pairs of vertices unspecified, and
prescribe $27$ for edges. All multiplicities on vertices have
absolute value one, and the same two triangles on the Eisenstein
units give the equivalence with three-colourability. At most
$\binom{r-3}2$ entries remain unspecified. Membership in NP follows
from the anchored bound.
\end{proof}

\section{Full arrays and arithmetic recognition}
Divide by the fixed source factor, rejecting nonintegral results.
For signed degrees first solve the sign equations
$\epsilon_i\epsilon_j\epsilon_k=\operatorname{sgn}d_{ijk}$ on
nonzero triples by linear algebra over $\mathbb F_2$. Then use absolute
values. Algebraic degrees must be nonnegative. Denote the resulting
nonnegative array by $D$.

Let $K$ be $\Q(i)$ or $\Q(\zeta)$, with integer ring $R$ and
$N(z)=z\bar z$. For rational morphisms take $K=\Q$, $R=\Z$ and
$N(z)=z^2$. In this section the two predicates on positive integers are
\[
 \mathcal N_R=\{N(z):0\ne z\in R\},\qquad
 \mathcal C_R=\{a^3 N(z):a\in\Z_{>0},\ 0\ne z\in R\}.
\]

\begin{theorem}\label{full}
For either three-column source the full-array question, with entries written in binary
and arbitrary width, is polynomial-time truth-table equivalent
to membership in $\mathcal N_R$ and $\mathcal C_R$ together. Both
predicates reduce individually to four labels. Consequently full-array
membership is in $\mathrm{NP}\cap\mathrm{coNP}$ and is deterministic
polynomial time with prime decompositions of the entries given.
For $R=\Z$ the norm predicate is just the square test.
\end{theorem}

The hard part of sufficiency is a common lattice for all rows.
At a split prime the two valuations can distribute the required
integrality differently. Treating them independently without enforcing
one common basis can introduce spurious obstructions.

\subsection{Recovering a projective chart}
Call a nonzero triple a basis. Delete labels occurring in none,
since they can be assigned zero multiplicity. The zero array needs no
test. Choose a basis $B=(1,2,3)$. We first decide whether there are
rows $z_i\in K^3$ with $z_B=I_3$ and positive rationals $a_i,g$ such
that for every triple $J$,
\begin{equation}\label{projective}
 D_J=g\prod_{i\in J} a_i\,N(\det z_J).
\end{equation}
For a realization by primitive rows this follows by changing basis
and rescaling rows, with their norms absorbed into the weights.

\begin{lemma}\label{chart}
A constant number of candidate charts suffices. They can be
constructed and checked in deterministic polynomial time.
\end{lemma}
\begin{proof}
For a nonbasis label $v$, the ratio
$D_{B-i+v}/D_B$ specifies the support of the row and equals
$(a_v/a_i)N(z_{vi})$. In the bipartite graph on the three axes
and other labels, make every entry along a spanning forest one by
row and axis rescalings. This determines the positive $a$'s along
the forest up to a common factor per component. Fix one weight
per component to be one, put $g=D_B/(a_1a_2a_3)$ and compute all
entry norms. The remaining component rescalings preserve
\eqref{projective} when each basis uses the same number from each
component, as it must in any realization. Reject violations of this
count. An isolated axis is allowed.

Here is a choice of forest and a polynomial reconstruction. For each
pair of axes $i,j$, the labels supported on both give ratios
$u_v=z_{vj}/z_{vi}$. Their norms and all $N(u_v-u_w)$ are known.
Indeed the determinant with the third axis equals, up to sign,
$z_{vi}z_{wi}(u_w-u_v)$. Once one nonzero reference ratio is fixed,
all the ratios in that pair are determined up to reflection about
its real line. Divide by the reference, so its value is one. The
distances to zero and one give the real parts. In
$K=\Q(\sqrt{-b})$, $b=1$ or $3$, each remaining coefficient of
$\sqrt{-b}$ is fixed up to sign by a rational square test. A single
non-real ratio fixes all other signs by distances to it. Over $\Q$
only the real parts are allowed.

If a label has all three coordinates nonzero, put its three edges in
the forest and attach every other label by a single edge. It provides
reference ratio one in every pair. Otherwise form the graph on the
three axes, joining pairs that occur together. For each edge of a
spanning forest of this graph use both entries of one reference row
and attach all other labels by one entry. A further reference ratio
is needed only for a triangle. Then after permutation the three rows
are $(1,1,0),(0,1,1),(1,0,u)$. The modulus squared of $1+u$ follows
from their determinant, so there are at most two choices for $u$.
Recover each row starting with its unit entry and check all pair
ratios, norms and triples. There are at most two choices per axis
pair and two for the extra triangle parameter. Forest paths have
bounded length since there are only three axes. Thus the rational
operations and square tests have polynomial bit cost.
\end{proof}

\subsection{The integral criterion}
Call a rational prime restricted if it is inert in the imaginary
quadratic case. Over $\Q$ call every prime restricted.
Unique factorization in these rings shows that $n\in\mathcal N_R$
precisely when its restricted valuations are even, and that
$n\in\mathcal C_R$ precisely when none of its restricted valuations
is one. In the latter case remove one cube for every odd restricted
valuation at least three.

\begin{theorem}\label{integralcriterion}
Suppose \eqref{projective} holds. The array has an integral realization
if and only if for each restricted prime $p$ there are bits
$e_i\in\{0,1\}$ such that at every basis $J$,
\begin{equation}\label{valtest}
 \sum_{i\in J}e_i\le v_p(D_J),\qquad
 \sum_{i\in J}e_i\equiv v_p(D_J)\pmod2 .
\end{equation}
This criterion is independent of the chosen chart.
\end{theorem}

\begin{proof}
Necessity follows by taking the multiplicity valuations modulo two.
For sufficiency write $P_J=\det z_J$. Seek a column basis $A$ of
a full lattice in $K^3$ with $N(\det A)=g$. If $c_i$ generates
the fractional ideal of the coordinates of $z_i A$, the primitive
row $z_i A/c_i$ will have multiplicity $a_i N(c_i)$. We can change
the $a_i$ by a common positive rational factor per support component, correcting
$g$ by its inverse raised to the number of axes in that component.
This preserves \eqref{projective}.

For each restricted prime adjust the $a_i$ so that
$v_p(a_i)\equiv e_i\pmod2$. This is possible because the difference
of the two parities is constant along every edge: subtract the
congruences for $B$ and $B-i+v$ and use even norm valuations.
Then $v_p(g)$ is even. Only finitely many primes require an adjustment.
At such a place $\mathfrak p$ over $p$, put
$l_i=(e_i-v_p(a_i))/2$ and ask that the minimum coordinate valuation
of $z_i A$ be at least $l_i$.
The lattice of columns satisfying these conditions has determinant
valuation
\begin{equation}\label{latcost}
 L(l)=\max_{J}\left(\sum_{i\in J}l_i-v_{\mathfrak p}(P_J)\right).
\end{equation}
Indeed it is dual to the row lattice generated by the rows scaled
by a uniformizer to powers $-l_i$, whose determinant ideal is generated
by its maximal minors. By \eqref{valtest} the required determinant
valuation $v_p(g)/2$ is at least $L(l)$. Pass to a sublattice of
that valuation by multiplying a basis column by a power of a uniformizer.
At a ramified prime the norm has valuation $v_{\mathfrak p}$.
Take $l_i=-v_p(a_i)$ and target $v_p(g)$. Integrality of each $D_J$
gives the required inequality directly.

At a split prime use $w_J=v_{\mathfrak p}(P_J)$ and
$w'_J=v_{\bar{\mathfrak p}}(P_J)+\sum_{i\in J}v_p(a_i)$.
The weight-splitting lemma below gives integral $l_i$ such that
\[
 \min_J(w_J-l(J))+\min_J(w'_J+l(J))=\min_J(w_J+w'_J),
 \qquad l(J)=\sum_{i\in J}l_i.
\]
Impose bounds $l_i$ and $-v_p(a_i)-l_i$ at the two places respectively.
By \eqref{latcost} their two minimal costs add to
$-\min_J(w_J+w'_J)\le v_p(g)$. Increase one determinant valuation to
attain equality. This makes all required multiplicities integral at $p$.

Outside finitely many places take the standard lattice. These local
lattices glue by intersection in $K^3$: after clearing denominators
they lie between a common nonzero ideal times $R^3$ and $R^3$, where
the Chinese remainder theorem gives independent primary components.
The resulting lattice is free because $R$ is principal. Its basis
matrix $A$ has the required determinant norm by positivity and all
prime valuations. The indicated primitive rows now realize $D$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.86cm,font=\small,>=Stealth]
\foreach \i in {1,2,3}{
 \node[draw=deepsea,fill=mist,circle] (a\i) at (0,-\i) {$i_\i$};
 \node[draw=lagoon,circle] (b\i) at (3,-\i) {$j_\i$};
 \draw[->,deepsea,thick] (a\i)--(b\i);}
\draw[->,lagoon,thick](b1)--(a2);
\draw[->,lagoon,thick](b2)--(a3);
\draw[->,lagoon,thick](b3) -- (3,-3.85) -- (-.9,-3.85) |- (a1);
\node[anchor=west,align=left] at (5,-2)
{\textcolor{deepsea}{Forward matching}\\
$w_{B-i+j}-w_B$\\[6pt]
\textcolor{lagoon}{Reverse matching}\\
$w'_{B-i+j}-w'_B$};
\end{tikzpicture}
\caption{The two matchings of an exchange cycle replace the same
subset of a basis. On a shortest cycle of minimum mean cost each
matching gives the unique lowest term at its own valuation.}
\end{figure}

\begin{lemma}[Splitting two determinantal valuations]\label{splitval}
For the two weights above some integral $l$ makes a common basis minimize
both $w_J-l(J)$ and $w'_J+l(J)$.
\end{lemma}
\begin{proof}
This is the determinant case of valuated matroid intersection
\cite{Murota}. We include the argument. Let $B$ minimize $w+w'$.
On exchanges $B-i+j$ put forward arc $i\to j$ of cost
$w_{B-i+j}-w_B$ and reverse arc of cost $w'_{B-i+j}-w'_B$.
If there is no negative cycle, integral shortest distances $l$ from
a new zero-cost source satisfy all difference inequalities.
The two resulting weights are minimal at $B$ on single exchanges,
hence on all bases. Indeed use the chart with $B$ the identity in
each valued representation. The single exchanges give entry valuations,
and every term of a replacement determinant obeys the summed bound.

Otherwise take a cycle of least mean cost $\mu<0$, of least length
among these. Subtract $\mu$ from every arc cost. Now there is no
negative cycle, so subtract a potential difference to make all costs
nonnegative. The chosen cycle is tight. Every other arc between its
vertices has positive reduced cost, since a tight chord would close
a shorter tight cycle. Its forward matching thus uniquely minimizes
the sum of the original forward costs on these vertices. The potential
and mean shifts are constant in total over matchings. The reverse
matching likewise uniquely minimizes the second sum. In each replacement
determinant the unique lowest term cannot cancel. The modified basis
therefore changes $w+w'$ by the total original cost of the cycle,
which is negative. This contradicts minimality of $B$.
\end{proof}

\subsection{Two fixed predicates suffice}
\begin{proof}[Proof of Theorem~\ref{full}]
After Lemma~\ref{chart}, decompose the positive entries as
$D_J=\prod_b b^{n_{Jb}}$ on a pairwise coprime list of integers $b>1$.
Repeatedly split two distinct overlapping factors by their gcd,
merging equal factors. Each step reduces the product of the distinct
factors by at least two, so the number of steps is polynomial in
the input length. Keep the exponents by substitution.

For one factor write $n_J=n_{Jb}$. At a restricted prime of multiplicity
$s$ in $b$ the valuations in \eqref{valtest} are $s n_J$.
For even $s$ zero bits work. For odd $s$ the congruences are fixed,
and for $s\ge3$ the only inequalities that matter are those with
$n_J=0$. Thus test the two patterns $s=1,3$.
Each takes polynomial time. The bits of the three anchor labels
determine every other bit by a single replacement. Try the eight
initial choices and test all bases. If $s=3$ fails, require
$b\in\mathcal N_R$. If only $s=1$ fails, require $b\in\mathcal C_R$.
Otherwise impose nothing. These are nonadaptive tests.

Conversely take four labels with the four normalized entries
$(D_{123},D_{124},D_{134},D_{234})=(1,1,n,n)$. The first two
entries force unit multiplicities, hence $n$ must be a norm.
The standard frame with fourth row $(z,z,1)$ realizes every such
$n=N(z)$. For the cube-times-norm test take all four entries $n$.
The chart with fourth row $(1,1,1)$ and $g=n$ works. At a restricted
prime all four bits must be equal, so valuation one is the sole
obstruction. This proves both reductions. Positive answers have
the short certificates of Theorem~\ref{star}. For a failed required
test a restricted prime with the offending exponent is a short
negative certificate: primality, valuation and the splitting type
modulo three or four can be checked in polynomial time. The chart
test and sign test are deterministic. This proves the complexity
claims.
\end{proof}

\begin{corollary}\label{tworeplace}
Suppose all triples containing at least one anchor label are prescribed
and some further label has three nonzero one-row replacements.
For the three-column sources this partial problem is in
$\mathrm{NP}\cap\mathrm{coNP}$ with the same upper bound using two predicates.
\end{corollary}
\begin{proof}
To construct the candidate list, use only the specified one- and two-row
replacements, since the full-support reference eliminates the triangle
parameter. The resulting constant list determines all missing magnitudes.
Reject nonintegral completions or conflicts, and apply Theorem~\ref{full}
to each survivor. Solve sign equations just on the specified triples.
For clarity, a row with all three one-row replacements zero must
have multiplicity zero, since the base is invertible. Such rows are
discarded after checking the specified zeros. There are only constantly
many completions, so rejection has a polynomial certificate by providing
one obstruction per completion.
\end{proof}

\section{A width bound for all three sources}
\begin{proposition}\label{profiles}
Full membership for all three sources is deterministic polynomial time
in the width and the largest absolute entry. This includes the four-column
spin case. In particular it is polynomial time for unary arrays.
\end{proposition}
\begin{proof}
Set repeated-index entries to zero. In any realization each row gives
a Hermitian matrix $H_i=b_i v_i^*v_i$ of rank at most one. The normalized
array is a symmetric trilinear form on these matrices, from polarizing
the determinant or the third elementary symmetric polynomial. Its
flattening thus has rational rank at most $9$ or $16$. Reject larger
rank. Choose a basis of the flattened rows. Enumerate their bounded
witnesses using the polynomial magnitude estimates from
Theorem~\ref{star}; only a constant number of rows are enumerated.
Recover each remaining matrix by the same rational linear combination
of the basis matrices as its flattened row.

To justify recovery, restrict the trilinear form to the span of the
$H_i$. Its radical there is zero for a nonzero array. Indeed on the
common row support of dimension three or four, $H=\sum H_i$ is
positive definite. In dimension three the contraction with $H$ has
signature $(1,-,\ldots,-)$ by congruence to the identity and the
formula $(\operatorname{Tr} X)^2-\operatorname{Tr}(X^2)$. In dimension four this is the mixed
Hodge index form obtained by inserting $H$ and the identity in the
determinant polarization. For an elementary verification diagonalize
$H$ with entries $h_i>0$. The off-diagonal directions are negative
with weights $h_k+h_l$ on the pair complementary to $k,l$.
On diagonals the symmetric matrix has zero diagonal and entries
$h_k+h_l$ at complementary pairs. Its determinant is
$a^2+b^2+c^2-2ab-2ac-2bc$ with
$a=(h_1+h_2)(h_3+h_4)$ and the other two pairings $b,c$.
All strict triangle inequalities hold since $b+c-a=2(h_1h_2+h_3h_4)$
and cyclically, so the determinant is negative. Continuity from
$H=I$ gives the signature. The span contains the positive vector $H$,
so restriction is nondegenerate. If the common support is a
three-plane in four dimensions, the restricted cubic is its determinant.
This proves the recovery assertion.

Finally check every matrix for integrality, positivity and rank
at most one, and every triple for the required value. A nonzero
integral positive rank-one matrix has form $b v^*v$ with primitive
row $v$ over the stated ring. Indeed its row line has a primitive
generator over the principal ideal domain, and a B\'ezout column
evaluates the scalar to an integer. For rational morphisms use real
symmetric matrices and ordinary integral rows. This proves the time
bound by fixed-dimensional enumeration.
\end{proof}

\section{Open question}
For full four-column arrays on the spin threefold, is there a
polynomial truth-table reduction to a finite list of fixed arithmetic
predicates on integers, as in Theorem~\ref{full}?

The file \texttt{check\_degrees.py} checks the determinant gates on a
finite integer grid, enumerates the graph on the six units and checks the sign constraints.
\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}